\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,xcolor,hyperref}
\calclayout
\definecolor{ink}{rgb}{0.04,0.22,0.36}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Rectangular quantum factorial ideals and an obstruction to diagonalization},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\pos}[1]{\left[#1\right]_+}
\newcommand{\ph}{\Phi}
\title[Rectangular quantum factorial ideals]{Rectangular quantum factorial ideals and an obstruction to diagonalization}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 13, 2026}
\begin{document}
\begin{abstract}
We compute a family of quantum factorial ideals attached to rectangles by localizing at a prime and the sign root. For a prime $p$ and $p<r<2p$ with $r\le m$, the localized ideal has $r-p+1$ explicit monomial generators in $1+Q$ and the cyclotomic polynomial of index $2p$. We use the formula to rule out diagonal forms for a pair of complementary matrices subject to two conditions on their entry ideals. The obstruction works over the integral Laurent polynomial ring for every $3\le r\le m$ and permits arbitrary independent changes of row and column bases. No identification with a particular Gram matrix is assumed.
\end{abstract}
\maketitle

\section{The ideal and the matrix question}
An entry of a diagonal form of a matrix with a complementary factor must divide the scalar in the product. This simple restriction becomes stronger if we know the ideals generated by the entries of \emph{both} matrices. We give a family where the second ideal forces more divisibility in the complementary factor than the scalar can supply.

Work over $R=\Z[Q,Q^{-1}]$ or a localization of $R$. Write
\[
 [a]_Q=1+Q+\cdots+Q^{a-1},\quad
 f(a,b)=\prod_{\ell=a+1}^{b}[\ell]_Q,\quad g(b)=f(0,b).
\]
The first expression is used for $a\ge1$. Empty products equal one. For positive $r,m$ put
\[
 h(r,m)=\prod_{j=0}^{r-1} f(j,m+j).
\]
For a weak composition $n=(n_0,\ldots,n_m)$ of $r$ set $S_j=\sum_{i=0}^j n_i$. Define
\begin{equation}\label{eq:ideal}
 C(n)=\prod_{j=0}^{m-1} f(S_j+j,r+j)\, g(n_j)^{m-j},
 \qquad J(r,m)=(C(n)\mid n_0+\cdots+n_m=r).
\end{equation}
The variable $n_m$ participates in the constraint, even though its index does not appear in the product.

Fix a prime $p$. Set $A=R_{(p,1+Q)}$, $x=1+Q$, $y=\ph_{2p}(Q)$, where $\ph_d$ is the $d$th cyclotomic polynomial. Write $a_r=\lfloor r^2/4\rfloor$.

\begin{theorem}\label{th:formula}
If $p<r<2p$ and $r\le m$, then in $A$ one has
\begin{equation}\label{eq:formula}
 J(r,m)A=\left(x^{a_r+k(m-r+k)} y^{r-p-k}\ \middle|\ 0\le k\le r-p\right).
\end{equation}
\end{theorem}

For a square matrix $G$, let $I_1(G)$ denote the ideal generated by all its entries. Diagonal equivalence means that multiplication on the left and right by two independent invertible matrices gives a diagonal matrix. We impose no divisibility order on the diagonal.

\begin{theorem}\label{th:matrix}
Let $G,H$ be finite square matrices of the same size. Over the ring in question assume that
\begin{equation}\label{eq:hyp}
 I_1(G)=J(r,m),\quad I_1(H)\subseteq J(m,r),\qquad
 G U H V=h(r,m)\id
\end{equation}
for some invertible $U,V$. Neither $G$ nor $H$ is equivalent to a diagonal matrix in either of the following settings.
\begin{enumerate}
\item The ring is $A$, with $p<r<2p$ and $r\le m$.
\item The ring is $R$, with $3\le r\le m$.
\end{enumerate}
\end{theorem}

The motivating complementary product occurs for conjugate Specht forms in K\"unzer and Mathas \cite[Proposition 5.9]{KM}. Their Example 7.1 also gives a failure of diagonal equivalence for the partition $(3,3,2)$. The issue here is to deduce an obstruction from the particular ideals in~\eqref{eq:hyp}. Applying it to a given pair of Specht forms requires a separate identification of the entry ideals. We make no such assertion.

\section{Counting cyclotomic factors}
Modulo $p$, a root of $\ph_d$ has order equal to the part of $d$ prime to $p$. This follows by writing $d=p^b u$ with $p\nmid u$ and reducing the cyclotomic factorization of $X^u-1$ and its $p$-power substitutions. Since $[a]_Q=\prod_{d\mid a,\ d>1}\ph_d(Q)$, the only relevant indices in $A$ are
\[
                 2,\quad 2p,\quad 2p^2,\quad 2p^3,\ldots .
\]
For $p=2$ this list comprises precisely the powers of two greater than one.

For $e\ge2$, write $D_j(e)=\sum_{i=0}^j(n_i\bmod e)$, with least nonnegative residues. Counting multiples of $e$ in each product in~\eqref{eq:ideal} gives the exponent of $\ph_e$,
\begin{equation}\label{eq:expense}
 E_e(n)=\sum_{j=0}^{m-1}\left(\fl{\frac{r+j}{e}}-
                    \fl{\frac{D_j(e)+j}{e}}\right).
\end{equation}
Indeed the term from the factorials is $\sum_{j<m}\sum_{i\le j}\lfloor n_i/e\rfloor$, which cancels the contribution of the full blocks to $\lfloor (S_j+j)/e\rfloor$. Write $[z]_+=\max(z,0)$. Since $D_j(e)\le\min(r,(e-1)(j+1))$, we always have
\begin{equation}\label{eq:initial}
 E_e(n)\ge L_e(r,m):=\sum_{j=0}^{m-1}\pos{\fl{\frac{r+j}{e}}-j}.
\end{equation}
When $m\ge r$, summing $\lfloor(r-j)/2\rfloor$ over $0\le j<r$ gives $L_2(r,m)=a_r$.

\begin{lemma}\label{lem:bounds}
Suppose $p<r<2p$ and $r\le m$. For $b=\sum_{i=0}^m\lfloor n_i/2\rfloor$,
\[
 E_2(n)\ge a_r+b(m-r+b),\qquad E_{2p}(n)\ge [r-p-b]_+ .
\]
\end{lemma}
\begin{proof}
The number of odd parts in a prefix is at most $\min(j+1,r-2b)$. In~\eqref{eq:expense} this bounds the second floor for $e=2$ by the smaller of $j$ and $\lfloor(r+j)/2\rfloor-b$. Summation gives
\[
 E_2(n)\ge mb+L_2(r-2b,m)=mb+\fl{(r-2b)^2/4}.
\]
Here the sum defining $L_2$ is zero at first argument zero. For $e=2p$, all parts are less than $e$, so $D_j(e)=S_j$. For $2p-r\le j<p-b$, we have $S_j+j\le 2j+1+2b<2p$ while $r+j\ge2p$. Each such index contributes at least one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:formula}]
For an arbitrary composition take $k=\min(b,r-p)$. The exponents in Lemma~\ref{lem:bounds} imply that the generator indexed by $k$ on the right of~\eqref{eq:formula} divides $C(n)$.

Conversely choose $0\le k\le r-p$ and take
\[
 n_0=0,\quad n_1=2k+1,\quad n_j=1\ (2\le j\le r-2k),
 \quad n_j=0\ (j>r-2k).
\]
This is possible since $2k<r$. Then $D_j(2)=\min(j,r-2k)$, giving equality in the first bound. For $j>0$, $S_j=\min(r,j+2k)$. A nonzero contribution to $E_{2p}$ requires $j<r-2k$, so $r+j<4p$. Comparing the two floors shows that exactly the indices $2p-r\le j<p-k$ contribute one. The index zero contributes nothing. All higher factors have index at least $2p^2\ge4p$ and hence exponent zero. This gives each displayed generator up to a unit.
\end{proof}

\section{What a complementary diagonal entry must supply}
Let $H_e$ be the exponent of $\ph_e$ in $h(r,m)$. For each $e\ge2$ put
\[
 H_e=\sum_{j=0}^{r-1}\left(\fl{\frac{m+j}{e}}-\fl{\frac{j}{e}}\right),
 \qquad B_e=H_e-L_e(m,r).
\]
Each $B_e$ is nonnegative. For $e=2$ and $m\ge r$ we have
\begin{equation}\label{eq:two}
 B_2=\sum_{j=0}^{r-1}(j-\lfloor j/2\rfloor)=a_r.
\end{equation}
In fact $\lfloor(m+j)/2\rfloor\ge j$ on this range.

In the domain $A/(y)$ write a bar for the image of an element. Then $\bar x$ is a nonzero nonunit. To see this, view the quotient as a localization of $\Z[\xi]$ with $\xi$ a primitive $2p$th root of unity. We have $\xi\ne-1$ and the maximal ideal contains $1+\xi$. For $t\ge2$,
\begin{equation}\label{eq:tail}
 \overline{\ph_{2p^t}(Q)}\ \sim\ p\ \sim\ \bar x^{\,c_p},
 \qquad c_p=\begin{cases}p-1,&p\text{ odd},\\2,&p=2.\end{cases}
\end{equation}
The symbol $\sim$ denotes association. For odd $p$, $-\xi$ has order $p$, so $\ph_{p^t}(-\xi)=p$. Factoring $p=\prod_{i=1}^{p-1}(1-(-\xi)^i)$ gives the second association since each geometric sum is a unit modulo the maximal ideal. For $p=2$ use $\xi^2=-1$, $(1+\xi)^2=2\xi$ and $\xi^{2^t}+1=2$.

\begin{lemma}\label{lem:room}
For $p<r<2p$ and $m\ge r$,
\[
             c_p\sum_{t\ge2} B_{2p^t}\le m-r<(r-p)(m-p).
\]
\end{lemma}
\begin{proof}
The second inequality follows from $r-p\ge1$. Suppose first that $p$ is odd. Discarding the subtractions in $B_e$ and using the base-$p$ digit sum formula for the factorial valuation gives
\[
 (p-1)\sum_{t\ge2}B_{2p^t}\le
 \sum_{j=0}^{r-1}\pos{\fl{\frac{m+j}{2p}}-1}.
\]
Indeed for $u=\lfloor(m+j)/(2p)\rfloor$ one has
$(p-1)\sum_{b\ge1}\lfloor u/p^b\rfloor\le [u-1]_+$.
For $m<2p$ the right side vanishes. For $m\ge2p$ subtract one for each of the $r$ terms and bound the sum of the floors by
$\sum_{0\le j<2p}\lfloor(m+j)/(2p)\rfloor=m$.

For $p=2$ we have $r=3$, and the subtraction of the compulsory factors in the second ideal matters. For $e\ge8$ the three terms yield
\[
 B_e={\bf1}_{e\le m+1}+{\bf1}_{e\le m+2}+{\bf1}_{2e\le m+2}.
\]
There are at most $\lfloor u/a\rfloor$ integers $i\ge0$ for which $a2^i\le u$, since $i+1\le2^i$. The left side of the lemma is therefore at most
\[
 2\left(\fl{\frac{m+1}{8}}+\fl{\frac{m+2}{8}}+\fl{\frac{m+2}{16}}\right).
\]
For $3\le m\le10$ these bounds in order are $0,0,0,2,4,4,4,4$. For $m\ge11$ the expression is at most $(5m+8)/8\le m-3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:matrix}]
First work in $A$. The ring is a unique factorization domain, being a localization of one. Write $h=h(r,m)$. If either matrix admits a diagonal form, both admit diagonal forms with paired entries $d_i,e_i$ satisfying $d_i e_i=h$. Indeed, if $D=LGM$ is diagonal, then
\[
             D(M^{-1}UHV L^{-1})=h\id .
\]
The second factor must be diagonal since $h\ne0$. If $H$ admits a diagonal form first, cyclically rotate the original product, which is valid because all factors are invertible over the fraction field. Entry ideals are invariant under invertible left and right transformations.

By Theorem~\ref{th:formula}, the image of $J(r,m)$ modulo $y$ equals the nonzero ideal
\[
                (\bar x^{a_r+(r-p)(m-p)}).
\]
Only $k=r-p$ survives. Hence one diagonal entry $d$ of the form of $G$ survives, and $\bar x^{a_r+(r-p)(m-p)}$ divides $\bar d$. The paired entry of the form of $H$ belongs to $J(m,r)$. By~\eqref{eq:initial} it is divisible by $x^{L_2(m,r)}$ and by every $\ph_{2p^t}(Q)^{L_{2p^t}(m,r)}$ for $t\ge2$. After subtracting these exponents from those of $h$, and discarding all factors $y$ since $y\nmid d$, we find from~\eqref{eq:two} that
\[
                 d\mid x^{a_r}\prod_{t\ge2}\ph_{2p^t}(Q)^{B_{2p^t}} .
\]
Only finitely many exponents are nonzero. Reduction modulo $y$ and~\eqref{eq:tail} would now imply
\[
 \bar x^{a_r+(r-p)(m-p)}
 \mid \bar d
 \mid \bar x^{a_r+c_p\sum_{t\ge2} B_{2p^t}} .
\]
This contradicts Lemma~\ref{lem:room} in a domain with $\bar x$ a nonzero nonunit.

For $r=3$ take $p=2$. For $r\ge4$ Bertrand's postulate at $\lfloor r/2\rfloor$ supplies a prime $r/2<p<r$. The hypotheses and any diagonal equivalence over $R$ persist after localization at $(p,1+Q)$. The local assertion proves the global one.
\end{proof}

\begin{example}
At $r=m=3$ and $p=2$, the local ideal is $x^2(1+Q^2,x)$. After setting $Q=\mathrm i$, the image is generated by $(1+\mathrm i)^3$. The other entry ideal accounts for two of the four factors $x$ in the hook product. No hook has index at least eight. A surviving diagonal entry would thus have to divide $(1+\mathrm i)^2$ while being divisible by $(1+\mathrm i)^3$.
\end{example}

\section{Formal verification and scope}
The Lean 4.34.0 project states the results in \path{Quantum/Statement.lean} and proves them in \path{Quantum/Result.lean}. The theorem names are \texttt{Quantum.formula}, \texttt{Quantum.localized} and \texttt{Quantum.integral}. The formal local variable is $T=-Q$. The prime used for localization is the kernel of evaluation at $T=1$ modulo $p$, with primality proved in \path{Quantum.sheet_center}. Since $T$ is a unit there, this agrees with the localization used above. The second factor is $\ph_p(T)$ for odd $p$ and $\ph_4(T)$ for $p=2$.

The accompanying files include replay instructions and a finite check of the exponent formulas. The matrix result is conditional on~\eqref{eq:hyp}. The formalization makes no representation-theoretic identification of those hypotheses.

\section*{Provenance}
Jon McBee directed the investigation. OpenAI Codex contributed extensively to mathematical research, formal proofs, checks and drafting. This preprint is primarily AI-generated. No human verification or peer review is claimed.


\begin{thebibliography}{1}
\bibitem{KM}
M.~K\"unzer and A.~Mathas,
\emph{Elementary divisors of Specht modules},
\href{https://arxiv.org/abs/math/0309426}{arXiv:math/0309426},
Proposition~5.9 and Example~7.1.
\end{thebibliography}
\end{document}